\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,microtype}

\usepackage[margin=27mm]{geometry}
\usepackage{hyperref}
\hypersetup{hidelinks,pdftitle={Integral homology in cyclic covers of aspherical four-manifolds with fixed geography}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\T}{\mathbb{T}}

\newcommand{\Tor}{\operatorname{Tor}}

\newcommand{\vol}[1]{\lVert #1\rVert}
\newcommand{\relvol}[1]{\vol{#1,\partial #1}}
\title{Integral homology in cyclic covers of aspherical four-manifolds with fixed geography}
\author{}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For every pair of integers $n\geq |s|$ with $n\equiv s\bmod 2$ we construct
closed oriented smooth aspherical four-manifolds with Euler characteristic $n$,
signature $s$ and simplicial volume $nv$ for a single constant $v>0$.
We keep the integral first homology of the base fixed while adding prescribed
cyclic summands to the Alexander module of a primitive character. The summands
split integrally in every finite cyclic cover after specialization.
This gives unbounded first Betti numbers at each fixed degree having at least
two distinct prime factors. At every degree greater than one, including prime
powers, torsion can grow without bound while all rational first Betti numbers
in the tower stay fixed.
\end{abstract}

\section{The realization statement}
A marking of a connected manifold $M$ is an epimorphism
$\alpha\colon \pi_1(M)\to\Z$. Write $M[d]$ for the connected cover defined by
reducing $\alpha$ modulo $d\geq 1$, and $M[\infty]$ for the cover associated
to $\ker\alpha$. We write $H_1$ for integral homology and $b_1$ for its rank.
Let $\Lambda=\Z[x,x^{-1}]$. We let $x$ act on homology by the inverse of
the deck transformation obtained by lifting a loop of value $1$.
Thus $H_1(M[\infty])$ is the Alexander module in this convention. Put
\[
 \Lambda_\infty=\Lambda,\qquad
 \Lambda_d=\Lambda/(x^d-1)\quad (1\leq d<\infty).
\]
Call a polynomial $f\in\Z[x]$ reciprocal if $x^{\deg f}f(x^{-1})=f(x)$.

\begin{theorem}\label{th:real}
There is a constant $v>0$ with the following property. Fix integers
\[
 n\geq |s|,\qquad n\equiv s\pmod 2.
\]
There is a finitely generated abelian group $B=B_{n,s}$ such that for every
finitely generated abelian group $A$ the following holds. For each finite list
$\mathcal F$ of monic reciprocal integral polynomials of positive even degree
with $|f(1)|=1$, including the empty list, there is a marked closed connected
oriented smooth aspherical four-manifold $M_{\mathcal F}$ satisfying
\begin{align*}
 (\chi(M_{\mathcal F}),\sigma(M_{\mathcal F}),\vol{M_{\mathcal F}})
    &=(n,s,nv),\\
 H_1(M_{\mathcal F})&\cong B\oplus A.
\end{align*}
For all $d\in\{1,2,\ldots,\infty\}$ there are isomorphisms of
$\Lambda_d$-modules
\begin{equation}\label{eq:split}
 H_1(M_{\mathcal F}[d])\ \cong\
 H_1(M_{\varnothing}[d])\ \oplus\
 \bigoplus_{f\in\mathcal F}\Lambda_d/(f).
\end{equation}
Repeated entries count with multiplicity. The same marked reference manifold
$M_{\varnothing}$ works for all lists at fixed $n,s,A$.
\end{theorem}

The fixed summand $B$ is specified in the proof by a compact manifold with
two torus boundary components. We make no assertion that $B$ can be removed.
In particular a marking requires positive first Betti number. The theorem
is a sufficient realization result. It uses no conjectural restriction on
Euler characteristics or signatures.

\paragraph{Relation to earlier constructions.}
Edmonds \cite[\S9]{Edm} discusses the joint realization of Euler characteristic
and signature in a more restricted range. Capovilla \cite[Theorem 1 and
Remark 4.2]{Cap} constructs the entire diagonal $(n,n)$ and computes its
simplicial volume. We use his proof for $n=1$, retaining a boundary by
removing a torus fiber neighborhood in one of its pieces. Mixing orientations
then gives the numerical range above. The additional assertion here concerns
the simultaneous integral decomposition \eqref{eq:split} at fixed numerical
invariants and fixed base homology. Realization of monic Alexander polynomials
is classical in knot theory, for example \cite{Sto}. Our proof uses explicit
integral lattices and a computation of the boundary maps in the covers.
We do not claim priority for the numerical range or the algebraic ingredients
in isolation.

\section{A manifold with two torus boundary components}

We use the following gluing facts. When compact aspherical manifolds are
glued along entire aspherical boundary components that are $\pi_1$-injective
on both sides, the result is aspherical and the original pieces remain
$\pi_1$-injective. One can apply Whitehead's theorem as in
\cite[Theorem 3.1]{Edm} and the normal form theorem for graphs of groups.
Equivalently the universal cover is a tree of contractible vertex spaces
joined along contractible edge spaces. This also handles two pieces joined
along several components. All gluings below use smooth collars. Euler
characteristic adds since the seams are closed three-manifolds, and signature
adds by Novikov additivity. For a compact oriented manifold with boundary
we take the signature modulo the radical of the intersection form.
If all boundary components have amenable fundamental group, relative
simplicial volumes add under these gluings
\cite[Theorem 2.5 and Remark 2.6]{LMR}. We allow some boundary components
to remain unglued.

\begin{lemma}\label{lem:V}
There is a compact connected oriented smooth aspherical four-manifold $V$
with a single $\pi_1$-injective boundary component $\T^3$ and
\[
 \chi(V)=\sigma(V)=1,\qquad \relvol{V}=v>0.
\]
\end{lemma}
\begin{proof}
In the proof of \cite[Theorem 1, pp.~11--12]{Cap}, the manifold $X_1$
is obtained from $-W_\alpha$, $W_\beta$ and $W_\gamma$. These pieces
are supplied by Lemmas 2.5 and 2.2 and Corollary 3.2 of that paper,
respectively. In the notation there, $W_\beta$ is a $\T^2$-bundle over a
pair of pants, with boundary monodromies $B,B^3,B^{-4}$. All the old seams
are $\pi_1$-injective torus bundles over circles. Their groups are solvable.
For $n=1$ the Meyer function values used on p.~12 there sum to
$(1-1/3)+(1-3/3)+(-1+4/3)=1$. This is the signature of $W_\beta$.
The other two contributions to the signature are $-1$ and $1$.
The cited theorem and its Remark 4.2 therefore give
\[
 \chi(X_1)=\sigma(X_1)=1,\qquad
 \vol{X_1}=\relvol{W_\alpha}=:v>0.
\]
The positivity comes from the finite-volume complex hyperbolic interior
of $W_\alpha$.

Remove the inverse image of the interior of a closed disk in the interior
of the pair of pants. The modified piece $W'_\beta$ is a torus bundle over
a four-holed sphere. It is aspherical by the homotopy exact sequence.
Each boundary circle injects on fundamental groups in the base. Comparing
the short exact sequences of fundamental groups for the restricted and full
bundles shows that each boundary component injects in $W'_\beta$.
The new boundary is $\T^2\times S^1$, since the bundle extended over the disk.
Gluing back the other two pieces gives an aspherical manifold $V$ with the
claimed boundary injection.

To recover $X_1$ one fills this boundary with $\T^2\times D^2$. This last
piece has Euler characteristic and signature zero, the latter because a
parallel torus disjoint from the core represents the same homology class.
Thus the two numerical invariants of $V$ agree with those of $X_1$.
For simplicial volume we instead compare the two decompositions along
the \emph{old} seams. Both $W_\beta$ and $W'_\beta$ have zero relative
simplicial volume by \cite[Lemmas 2.2 and 4.1]{Cap}, with an extra identity
monodromy for the latter. Indeed one may use the linear torus bundle
defined by the stated monodromies, on which fiberwise multiplication by
two is a degree-four self-map of pairs. Additivity now gives
$\relvol{V}=\vol{X_1}$. No boundary injection in the disk filling is used.
\end{proof}

\begin{lemma}\label{lem:R}
For the integers in Theorem~\ref{th:real} there is a compact connected
oriented smooth aspherical $R$ with two $\pi_1$-injective boundary tori
$Q_+,Q_-$ and
\[
 (\chi(R),\sigma(R),\relvol{R})=(n,s,nv).
\]
There is a marking $\beta$ on $R$ restricting on $Q_\pm=\T^2\times S^1$
to $\pm 1$ on the oriented last circle and to zero on $\T^2$.
\end{lemma}
\begin{proof}
Let $S$ be a sphere with $n+2$ open disks removed and set $P=\T^2\times S$.
All its boundary components are $\pi_1$-injective, also when $n=0$ and $S$
is an annulus. The product has zero Euler characteristic, an orientation
reversing self-diffeomorphism and a self-map of degree two as a pair.
Thus both its signature and its relative simplicial volume vanish.
Attach $(n+s)/2$ copies of $V$ and $(n-s)/2$ copies of $-V$ along the
first $n$ boundary tori of $P$ by orientation reversing diffeomorphisms.
The gluing facts give the assertions about $R$.

On $\pi_1(S)$ take the homomorphism sending the first $n$ oriented
boundary circles to zero and the last two to $1,-1$. This respects their
single relation in homology. Pull back to $P$ and extend by zero on all
attached pieces. The homomorphisms agree along the seams, so van Kampen's
theorem gives the required marking.
\end{proof}

\section{Integral homology in the covers}

For an automorphism $U$ of an integral lattice $L_U$ of rank $2g\geq 2$
preserving a unimodular alternating form, let
\[
 D_U(\infty)=L_U,\qquad D_U(d)=L_U/(U^d-I)L_U\quad(d<\infty).
\]
The action of $x$ on both modules is induced by $U$.

\begin{lemma}\label{lem:cap}
There is a compact oriented smooth aspherical four-manifold $E_U$ with
one $\pi_1$-injective boundary torus and a marking $\tau$ such that
$\chi(E_U)=\sigma(E_U)=\relvol{E_U}=0$. In boundary coordinates
$(a,b,t)$ the marking is projection to the $t$-coordinate. At every level
the boundary is connected and
\[
 H_1(E_U[d])\cong
 \begin{cases}
   \Z a\oplus \Z t_d\oplus D_U(d), & d<\infty,\\
   \Z a\oplus D_U(\infty), & d=\infty.
 \end{cases}
\]
Here $t_d$ is the lift of $t^d$. The boundary inclusion sends $b$ to zero
and the other displayed boundary generators to the indicated free summands,
on which the deck action is trivial.
\end{lemma}
\begin{proof}
Let $F$ be an oriented genus-$g$ surface with one boundary component.
There is an orientation preserving diffeomorphism $h$ of $F$ inducing $U$
on $H_1(F)$, equal to the identity on a boundary collar. Indeed, first
realize $U$ on the closed surface by \cite[Theorem 0.1]{Put}.
The image of a parametrized oriented disk can be isotoped back to the
original parametrized disk by shrinking the disks, moving their centers and
matching oriented frames. By isotopy extension the diffeomorphism can
therefore be taken to fix the disk pointwise. Remove a smaller open disk,
which does not change first homology.

Take
\[
 E_U=S^1_a\times
 \big((F\times\mathbb R)/((y,u+1)\sim(h(y),u))\big).
\]
Let $b$ be the boundary circle of $F$ and use a point of $b$ to define the
time circle $t$. Projection to time induces $\tau$. The fibration over the
time circle gives asphericity. Since $g\geq 1$, the boundary loop of $F$
is a nontrivial product of commutators in a free group and has infinite
order. The injection of the boundary torus now follows from the exact
sequences of the bundles over the time circle. The $S^1_a$ factor gives
vanishing of all three invariants as in the proof of Lemma~\ref{lem:R}.

The finite cover replaces $h$ by $h^d$. Its mapping torus group splits
over the time subgroup using the chosen boundary point. Abelianization
gives the coinvariants $D_U(d)$ and the time summand. The infinite cover
is $S^1_a\times F\times\mathbb R$. In either case $b$ maps to zero
because it bounds $F$. Translation $(y,u)\mapsto(h(y),u-1)$, with the
$a$-coordinate fixed, is our chosen generator $x$. Hence its action on
the fiber is $U$ and it fixes the classes from the boundary. This proves
the module statements as well as the formulas for the inclusions.
\end{proof}

\begin{proposition}\label{prop:glue}
For fixed $n,s$ and every $U$ as above there is a marked closed connected
oriented smooth aspherical four-manifold $M(U)$ with
$(\chi,\sigma,\vol{\cdot})=(n,s,nv)$. There are $\Lambda_d$-modules $K_d$
independent of $U$ such that
\[
 H_1(M(U)[d])\cong K_d\oplus D_U(d)
 \qquad (1\leq d\leq\infty).
\]
\end{proposition}
\begin{proof}
Fix $J=\left(\begin{smallmatrix}0&-1\\1&1\end{smallmatrix}\right)$.
Attach $E_U$ and $E_J$ to $R$ along $Q_+$ and $Q_-$, respectively.
Send the time loop to the oriented last circle on each side. Send $b$ to
the first coordinate of the corresponding $\T^2$ and $a$ to the second,
choosing a sign on $a$ to reverse the boundary orientation. These product
identifications are fixed for all $U$. The markings $\tau,\beta,-\tau$
on $E_U,R,E_J$ respectively agree on the seams. They induce the desired
epimorphism. The geometric assertions follow from the gluing facts above.

At every level, even the infinite one, each of $R$, both caps and both
seams lifts to a connected space because the marking on each surjects
onto $\Z$. The gluing graph of these lifts is still a tree with three
vertices. The map on $H_0$ from the two seams to the three regions in
Mayer--Vietoris is injective. Consequently $H_1(M(U)[d])$ is the cokernel
of the equivariant map
\[
 H_1(Q_+[d])\oplus H_1(Q_-[d])
 \longrightarrow H_1(R[d])\oplus H_1(E_U[d])\oplus H_1(E_J[d]).
\]
On the last cap the deck action is inverted because its marking is $-\tau$.
By Lemma~\ref{lem:cap} the component of this map into $D_U(d)$ vanishes,
and the complementary map is independent of $U$. In particular it uses
the same boundary coordinates on the lifted tori at each finite level,
and only $a,b$ on $\T^2\times\mathbb R$ at the infinite level.
The cokernel of the complementary map is $K_d$, proving the splitting.
At $d=1$, $D_J(1)=0$ because $\det(J-I)=1$. Eliminating the two free
generators in each cap yields
\begin{equation}\label{eq:B}
 K_1\cong H_1(R)/\langle i_{+*}b,i_{-*}b\rangle ,
\end{equation}
where $i_\pm$ are the boundary inclusions in the specified coordinates.
\end{proof}

\section{The symplectic lattices}

The next argument records the integral module structure needed for
\eqref{eq:split}. The characteristic polynomial alone would not identify
the integral cokernels.

\begin{lemma}\label{lem:poly}
Let $f(x)=\sum_{k=0}^{2g}a_kx^k$ be monic and reciprocal, $g\geq 1$.
Multiplication by $x$ on $L_f=\Z[x]/(f)$ preserves a unimodular alternating
integral form. Thus it can be represented by an integral symplectic
automorphism $U_f$, and $D_{U_f}(d)\cong\Lambda_d/(f)$ for every $d$.
\end{lemma}
\begin{proof}
We have $a_0=a_{2g}=1$ and $a_k=a_{2g-k}$. Choose integers $q_j$ for
$-2g\leq j\leq 2g$ with $q_{-j}=-q_j$,
$q_0=\cdots=q_{g-1}=0$ and $q_g=1$. Determine the remaining positive
indices successively by
\begin{equation}\label{eq:rec}
 \sum_{k=0}^{2g}a_kq_{k-j}=0\qquad (j=g-1,g-2,\ldots,0).
\end{equation}
The new entry $q_{2g-j}$ always has coefficient one. For $j=g$ the sum
vanishes by antisymmetry, and for $g<j\leq 2g$ it is the negative of
the sum at $2g-j$ by reciprocity.

Write $e_i=x^i$ in $L_f$. Set $\langle e_i,e_j\rangle=q_{j-i}$ for
$0\leq i,j<2g$. Relative to the first and last $g$ basis vectors its
matrix is
\[
 \begin{pmatrix}0&H\\-H^{\mathsf T}&0\end{pmatrix},
 \qquad H_{ij}=q_{g+j-i}\quad (0\leq i,j<g).
\]
The matrix $H$ is upper triangular with diagonal entries one. Transforming
the last $g$ vectors by $H^{-1}$ gives an integral symplectic basis.
By \eqref{eq:rec} and its extension to all indices just proved, the
formula for the pairing continues to hold when an index is $2g$, using
$e_{2g}=-\sum_{k<2g}a_ke_k$. Simultaneously shifting both indices up by
one thus preserves the pairing, as required. Since $x$ is a unit in
$L_f$, the description of $D_{U_f}(d)$ follows by imposing $x^d=1$ at
finite levels.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:real}]
Write $A\cong\Z^r\oplus\bigoplus_{i=1}^\ell\Z/k_i\Z$ with $k_i\geq 2$.
Use the symplectic direct sum $U_0$ of $J$, $r$ copies of $T$ and one
copy of $S_{k_i}$ for each $i$, where
\[
 T=\begin{pmatrix}1&1\\0&1\end{pmatrix},\qquad
 S_k=\begin{pmatrix}0&-1\\1&2-k\end{pmatrix}.
\]
All the blocks have determinant one. The cokernel of $T-I$ is infinite
cyclic, and $S_k-I$ has determinant $k$ and a unit entry, giving cokernel
$\Z/k\Z$. The block $J$ ensures positive genus even for $A=0$.
Thus $D_{U_0}(1)\cong A$. For the list $\mathcal F$ choose
\[
 U=U_0\oplus\bigoplus_{f\in\mathcal F}U_f,\qquad
 M_{\mathcal F}=M(U).
\]
Proposition~\ref{prop:glue} and Lemma~\ref{lem:poly} give
\eqref{eq:split}. At $d=1$ every added term is $\Z/(f(1))=0$.
Take $B=K_1$ as in \eqref{eq:B}.
\end{proof}

\section{Separating ranks and torsion at finite degrees}

\begin{corollary}\label{cor:cycl}
Fix $n,s,A$ as above. Let $\mathcal I$ be the integers at least two having
at least two distinct prime divisors. For every finitely supported sequence
$(c_m)_{m\in\mathcal I}$ of nonnegative integers there is a marked $M_c$
as in Theorem~\ref{th:real} such that, for every finite $d\geq 1$,
\begin{align}
 H_1(M_c[d])&\cong H_1(M_\varnothing[d])\oplus
 \bigoplus_{m\in\mathcal I}
 \left(\frac{\Z[\zeta_m]}{(\zeta_m^d-1)}\right)^{\oplus c_m},
 \label{eq:cycl}\\
 b_1(M_c[d])-b_1(M_\varnothing[d])
   &=\sum_{\substack{m\in\mathcal I\\m\mid d}}\varphi(m)c_m.
 \label{eq:ranks}
\end{align}
Here $\zeta_m$ is a primitive $m$-th root of unity, and $x$ acts on each
added term by $\zeta_m$.
\end{corollary}
\begin{proof}
For $m\in\mathcal I$ the cyclotomic polynomial $\Phi_m$ is monic,
reciprocal of positive even degree and satisfies $\Phi_m(1)=1$.
Indeed $\prod_{r\mid m,\ r>1}\Phi_r(1)=m$ by factoring
$(x^m-1)/(x-1)$, and $\Phi_{p^a}(1)=p$ for a prime $p$ and $a\geq1$.
Induction gives the claim. Use $c_m$ copies of $\Phi_m$ in
Theorem~\ref{th:real}. The identification
$\Lambda/(\Phi_m)=\Z[\zeta_m]$ gives \eqref{eq:cycl}. Multiplication by
$\zeta_m^d-1$ is either zero for $m\mid d$ or invertible over $\Q(\zeta_m)$
otherwise, giving \eqref{eq:ranks}.
\end{proof}

\begin{corollary}\label{cor:degree}
Fix $n,s,A$ and a degree $d\geq2$. Among connected cyclic degree-$d$ covers
of closed oriented smooth aspherical four-manifolds with the fixed invariants
$(n,s,nv)$ and base first homology $B_{n,s}\oplus A$, the first Betti numbers
are unbounded if and only if $d\in\mathcal I$. In the unbounded case one can
keep the first Betti numbers at all levels of the chosen cyclic tower whose degrees
are not divisible by $d$ unchanged.
\end{corollary}
\begin{proof}
For $d\in\mathcal I$ take $c$ supported at $d$ and increase $c_d$.
If $d=p^a$ is a prime power, any connected cyclic covering $Y\to X$
of that degree satisfies
\[
 b_1(Y)\leq\dim_{\F_p}H_1(Y;\F_p)
 \leq d\cdot\dim_{\F_p}H_1(X;\F_p).
\]
The second inequality is the standard mod-$p$ monotonicity estimate
\cite[Theorem 1.6(1)]{EL}, applied to the covering subgroup and the whole
group. To see this directly, the regular module of the deck group over
$\F_p$ is $\F_p[u]/(u^d)$, with $u$ a generator minus one. The filtration
by powers of $u$ has $d$ trivial one-dimensional quotients. The cellular
chains of $Y$ over $\F_p$ are free over this ring, so the induced filtration
of the chains has $d$ successive quotients isomorphic to the chains of $X$
over $\F_p$. The homology exact sequences give the bound. The last
dimension is fixed by the integral homology of the base.
\end{proof}

For example, one copy of $\Phi_6=x^2-x+1$ contributes zero at level one,
$\Z/3\Z$ at level two and $(\Z/2\Z)^2$ at level three. Its contribution to
the first Betti number is two precisely at multiples of six.
The example also explains why keeping ranks fixed in
Corollary~\ref{cor:degree} need not keep the integral homology fixed.

\begin{theorem}\label{th:tors}
Fix $n,s,A$ and integers $2\leq d\leq N$. There is a family of marked
manifolds $M_C$ as in Theorem~\ref{th:real}, indexed by integers $C\geq3$,
for which the following hold.
\begin{enumerate}
\item For every finite $e\geq 1$ the rational $\Lambda_e$-modules
$H_1(M_C[e];\Q)$ and $H_1(M_\varnothing[e];\Q)$ are isomorphic.
\item For $1\leq e\leq N$ with $d\nmid e$ the same is true integrally.
\item The orders of $\Tor H_1(M_C[d])$ tend to infinity with $C$.
The genus of the surface used for the varying cap is independent of $C$.
\end{enumerate}
In particular, taking $N=d$ keeps all lower marked levels fixed integrally,
even when $d$ is a prime power.
\end{theorem}
\begin{proof}
Form the polynomial $P$ and symmetric Laurent polynomial $K$ given by
\[
 P(x)=\prod_{\substack{1\leq r\leq N\\r\neq d}}\Phi_r(x),
 \qquad K(x)=\big(P(x)P(x^{-1})\big)^2.
\]
Let $l=\deg P$ and $L=2l+1$. Since $P$ is monic with constant coefficient
$\pm1$, the highest and lowest terms of $K$ have exponents $2l,-2l$ and
coefficient one. Hence
\[
 f_C(x)=x^L\big(1+K(x)(C+x+x^{-1})\big)
\]
is monic and reciprocal of degree $2L$, and $f_C(1)=1$ by the factor
$\Phi_1$ in $P$. Use the single entry $f_C$ in Theorem~\ref{th:real}.

For $|z|=1$ we have $K(z)=|P(z)|^4$ and $C+z+z^{-1}\geq C-2>0$.
Thus $f_C$ has no roots on the unit circle. The added module at level
$e$ is the cokernel of multiplication by $f_C$ on the free abelian
group $\Lambda_e$ of rank $e$. Over $\mathbb C$ evaluation at all $e$-th
roots of unity diagonalizes this map. Therefore its cokernel is finite
of order
\begin{equation}\label{eq:prod}
 \prod_{z^e=1}|f_C(z)|
 =\prod_{z^e=1}\big(1+|P(z)|^4(C+z+z^{-1})\big).
\end{equation}
This proves the rational assertion at every finite level.
When $e\leq N$ and $d\nmid e$, each $e$-th root of unity has order
different from $d$ and is a zero of $P$. The product equals one, so the
added integral module vanishes. At $e=d$ the primitive $d$-th roots are
exactly the roots in the product where $P$ is nonzero. The product
grows as a polynomial in $C$ of degree $\varphi(d)$ with positive leading
coefficient. The order of the torsion subgroup is multiplied by this
product by \eqref{eq:split}. Finally $L$ is independent of $C$.
\end{proof}

\begin{corollary}
For each choice of $n,s,A$ there are infinitely many homotopy types of
manifolds realizing the same $(\chi,\sigma,\vol{\cdot},H_1)$ and the same
rational first homology with deck action at every finite marked level.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{th:tors} at $d=N=2$. A finitely generated group has
only finitely many subgroups of index two. Finitely many isomorphism
types of fundamental groups would therefore bound the torsion orders
of the abelianizations of all their index-two subgroups. This contradicts
the theorem.
\end{proof}

\paragraph{Scope.}
The tower comparisons use the chosen epimorphisms. They do not classify
the other cyclic covers of a given manifold. Neither the value of the
smallest possible base homology nor a converse to the numerical realization
is established here. The geometric input is the construction in the
version of \cite{Cap} listed below, including its calculation of signature.
The companion file \texttt{check\_geography\_ba55.py} checks the lattice identity, finite specializations and sample torsion multipliers in exact arithmetic. It is not an input to the geometric gluing or to the proofs.

\noindent AI tools used: ChatGPT
\end{document}